\documentclass[11pt]{article}
\usepackage[a4paper,margin=30mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\author{Akram Younso\\ \small Project director and contact person, Aky-lab\\
\small\href{mailto:AkramYounso@protonmail.com}{\texttt{AkramYounso@protonmail.com}}}
\date{12 December 2026}
\title{A ranked-degree obstruction to graceful leaf insertion}
\begin{document}\maketitle
\begin{abstract}
In a graph with one edge of each difference $1,\ldots,m$, the degrees
in rank order determine the degree vector of an auxiliary simple graph.
Its entries are the tail sums of the ranked degrees minus one per term.
We use a graphicality inequality to give infinitely many gracefully
labeled trees with a prescribed leaf extension for which every insertion
slot fails, even under arbitrary rewiring preserving the degree at each
rank. Two explicit disjoint transpositions give a graceful labeling of
each target. We also exhibit arbitrarily large ranked profiles with exactly two full-spectrum realizations, both cyclic.
\end{abstract}

\section{Reading a degree sequence from edge starts}
Work on the fixed vertex ranks $0,\ldots,m$. Suppose there is one edge
of each difference $d=1,\ldots,m$, with endpoints $(a_d,a_d+d)$.
Dagal and Hugo \cite{dh} group graceful incidence matrices using the
degrees of their original graphs. Here we keep track of which rank
owns each degree and use the starts of the difference diagonals to
produce a second simple graph.

\begin{theorem}
If $\delta_i$ is the degree at rank $i$, the integers
\[
 b_j=\sum_{i=j+1}^{m}(\delta_i-1),\qquad 0\le j<m,
\]
are the degrees, in the indicated order, of a simple graph on
$0,\ldots,m-1$. For a tree these degrees are weakly decreasing.
\end{theorem}
\begin{proof}
For each $d$ insert into an auxiliary graph all pairs $(i,i+d)$ with
$0\le i<a_d$. The last endpoint is at most $m-1$. Distinct
differences cannot insert the same edge. To see the degrees, start
with every $a_d=0$, the star at zero. Its prefix degree sum through
$j<m$ is $m+j$ and the auxiliary graph is empty. Increasing one start
from $i$ to $i+1$ slides both ends of the corresponding original
edge up one. The prefix sum decreases by one exactly at $j=i,i+d$,
which are the endpoints of the newly inserted auxiliary edge.
Consequently its degree at $j$ is $m+j-\sum_{i=0}^j\delta_i$.
The handshake identity gives the formula. For a tree all original
degrees are positive and $b_j-b_{j+1}=\delta_{j+1}-1$.
\end{proof}

Counting the incidences of the first $k$ auxiliary vertices gives
the necessary Erd\H{o}s--Gallai inequality \cite{eg}
\[
 \sum_{i<k} b_i \ \le\ k(k-1)+\sum_{i\ge k}\min(k,b_i).
\]
The first term bounds the twice-counted internal edges and each other
vertex contributes at most $\min(k,b_i)$. Thus a violation rules out
every realization having those ranked degrees and the full palette,
even if disconnected realizations are allowed.

\section{Every insertion slot can fail}
\begin{theorem}
For every $s\ge0$ take the donor on ranks $0,\ldots,4+s$ with edges
$12,24,03,04$ and pendant edges from zero to $5,\ldots,4+s$.
Attach a new leaf at vertex 2. No insertion of its rank preserving
the old order produces ranked degrees compatible with a full difference
palette, even after degree-preserving rewiring. A fixed pair of
transpositions after one insertion realizes the original target shape
gracefully for every $s$.
\end{theorem}
\begin{proof}
The donor uses each length once. First let $s=0$. The old vertices
after attachment have degrees $(2,1,3,1,2)$ in the donor order.
Insert a degree one at each possible rank. The formula gives the
following failed inequalities, with sides evaluated at the listed $k$.
\[
\begin{array}{c|c|c|rr}
\text{new rank}&(b_0,\ldots,b_4)&k&\text{left}&\text{right}\\ \hline
0&(4,3,3,1,1)&3&10&8\\
1,2&(3,3,3,1,1)&3&9&8\\
3,4&(3,3,1,1,1)&2&6&5\\
5&(3,3,1,1,0)&2&6&4
\end{array}
\]
For positive $s$, insertion at zero puts leaves at both extremes.
With $m=5+s$ this forces $b_0=m-1$ and $b_{m-1}=0$, a universal
vertex and an isolated vertex in the same auxiliary graph.
At any other insertion, rank zero remains the padded hub.
Remove the last $s$ degree-one entries and reduce its degree by $s$.
Each deletion of a trailing one removes a trailing zero of the auxiliary
vector and the change at rank zero affects none of the remaining tail
sums. Graphicality would imply graphicality after deleting these isolated
vertices, contradicting a row of the table. This reduction works even
when the inserted leaf itself lies in the trailing run of ones.

For the repair, insert the new leaf at rank 3 and transpose ranks
$(1,2)$ and $(4,5)$. The old five vertices receive $0,2,1,5,4$,
respectively. Their four original edges have differences $1,3,5,4$,
and the prescribed new edge supplies 2. The padding leaves supply
all remaining lengths $6,\ldots,5+s$.
\end{proof}

Graphicality is a necessary test. Reconstructing a prescribed tree
also requires a realization with an initial segment on each difference
diagonal and with the right boundary edges. For example, the following ranked profile and auxiliary degrees illustrate the distinction:
\[ (3,1,3,1,1,3,1,1,2)\qquad\longmapsto\qquad(5,5,3,3,3,1,1,1). \]
Exhaustive enumeration of the $8!$ choices of starts at eight edges
finds exactly two boundary rows for this profile,
$(2,4,2,1,0,2,0,0)$ and $(4,1,2,2,0,2,0,0)$.
Both contain the cycle $0,5,2,8,0$. Either row alone gives a
counterexample to Conjecture~4.1 as stated in version~1 of \cite{dh}:
every vertex has positive degree, yet the graph contains a cycle.
The enumeration establishes the stronger fact that the same ranked
profile has no tree realization with the full palette. This last calculation is finite;
the obstruction and repair above hold for every padding size by proof.

\paragraph{Persistence of the two realizations.}
For each $s\ge0$ increase the first entry of the displayed profile by
$s$ and append $s$ ones. Exactly two full-spectrum graphs still realize
this ranked vector, both cyclic. Indeed at the current maximum rank $m$
the edge $0m$ is forced by its length. When the last degree is one this
is its only incident edge. Stripping the top $s$ vertices thus recovers
the displayed profile, and conversely each original graph extends
uniquely by the forced edges. The auxiliary degrees merely acquire
trailing zeros. This yields arbitrarily large graphical auxiliary
sequences for which the full spectrum and the ranked degrees can
coexist but no tree realizes both.

\paragraph{Project and research support.}
Akram Younso directed the project and serves as contact. AI agents developed the arguments and verification code. Codex prepared and checked the manuscript. We welcome support from AI laboratories for model access and computing time to extend the proofs and their formal verification.

\smallskip\noindent{\small Manuscript and TeX source licensed under \href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.}\end{document}